\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[letterpaper,left=0.95in,right=0.95in,top=0.98in,bottom=0.94in,headheight=14pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{fancyhdr}
\definecolor{deep}{HTML}{172E43}
\definecolor{accent}{HTML}{006C65}
\definecolor{pale}{HTML}{EDF6F4}
\definecolor{muted}{HTML}{465F70}
\usepackage[colorlinks=true,urlcolor=accent,linkcolor=accent,citecolor=accent,pdftitle={A greedy series for sets of multiples | Erdos 691}]{hyperref}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}

\newcommand{\dd}{\underline d}
\newcommand{\heading}[1]{\par\vspace{3pt}{\sffamily\bfseries\color{deep}\fontsize{20}{23}\selectfont #1\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\vspace{3pt}{\sffamily\bfseries\large\color{accent}#1\par}\nobreak}
\newcommand{\lead}[1]{{\sffamily\bfseries\color{deep}#1}\enspace}
\newcommand{\panel}[1]{\par\vspace{1pt}{\setlength{\fboxsep}{10pt}\noindent\colorbox{pale}{\begin{minipage}{\dimexpr\linewidth-2\fboxsep\relax}#1\end{minipage}}}\par\vspace{1pt}}
\newcommand{\source}[2]{\par\hangindent=2.2em\hangafter=1\makebox[2.2em][l]{\sffamily\bfseries\color{accent}[#1]}#2\par}
\begin{document}
\raggedbottom
\setlength{\abovedisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{4pt}
\newcommand{\I}{I}
\newcommand{\norm}[1]{\left\|#1\right\|_2}
\newcommand{\Av}{\mathbb E}
\newcommand{\D}{\mathcal D}
\newcommand{\II}{\mathbf 1}
\newcommand{\vl}{\varepsilon}
\newcommand{\na}{\mathcal A}
\pagenumbering{roman}
\vspace*{14pt}
{\sffamily\bfseries\fontsize{26}{29}\selectfont\color{deep}A greedy series for sets of multiples\par}
{\sffamily\large\color{accent}An arithmetic criterion for density one\par}
\vspace{5pt}
\sub{Abstract}
Let $M_A$ be the set of positive integers divisible by at least one member of $A$. A greedy algorithm computes a sequence of rational lower bounds converging to the lower natural density of $M_A$. At step $t$ it compares at most $t^2$ candidates, each the least common multiple of an available input and either $1$ or a previously selected integer. This yields an arithmetic divergence criterion for density one, as asked in Erd\H os problem 691.

The proof uses two estimates. The first controls the mean squared residual on the multiples of each available input, even though many intersections never enter the candidate set. The second bounds the harmonic weight of every finite union of sets of multiples by its density times the full harmonic weight at every cutoff.

\sub{Relation to earlier work}
Davenport and Erd\H os [2] give a series for lower density by measuring the part newly covered by each input. The summands here arise from signed corrections and can remain positive after all inputs have appeared. For $A=\{2,3\}$ in that order, adding $3$ covers a further $1/6$ of the integers, while the second greedy gain is $1/12$.

Each update is a matching pursuit step [4] with a normalized divisibility indicator. The available choices depend on earlier selections. The main question is whether these restricted choices still recover the entire lower density. Howe, Huffman, Kohlmeyer and Kruer [3] give a different proposed criterion using divisor-closed families on consecutive prime blocks.

\sub{Formalization and disclosure}
The attached Lean 4 formalization proves both parts of Theorem 1, including the algorithm, its tie rule and the finite approximation argument. It also proves the arithmetic formulation for arbitrary sets on page 4. The project uses Lean and mathlib v4.24.0. Page 4 lists the main declarations. The verification archive includes a kernel replay and an axiom audit.

OpenAI ChatGPT (Codex) selected the problem, searched the literature, developed the arguments, drafted this paper, wrote the Lean files and ran the checks. Additional AI agents contributed to the formalization and internal review. No claim of priority or independent peer review is made.

\vfill
{\small\color{muted}Keywords\quad Sets of multiples, Behrend sequences, greedy approximation, density.}
\clearpage
\pagenumbering{arabic}
\heading{The density criterion}
Erd\H os [1, p.~77] asked when almost every positive integer is divisible by an element of a given set $A\subseteq\N=\{1,2,\ldots\}$. An $A$ with this property is called a \emph{Behrend sequence}. Write
\[
 M_A=\{x\ge1:a\mid x\text{ for some }a\in A\},\qquad
 \dd(M_A)=\liminf_{X\to\infty}\frac{|M_A\cap[1,X]|}{X}.
\]
Write $d$ for natural density when it exists. For $A=\varnothing$ the density is zero. If $1\in A$ it is one. In all other cases choose a sequence with range $A$. Let $A_t$ be the set of its first $t$ entries. Repetitions are allowed, so a finite list can repeat its last entry indefinitely. Write $[a,b]$ for the least common multiple and $(a,b)$ for the greatest common divisor.

\sub{The arithmetic rule}
Set $d_0=1$ and $S_0=0$. At step $t\ge1$, form the following set and signed coefficients.
\[
 \D_t=\{[a,d_j]:a\in A_t,\ 0\le j<t\},\qquad
 B_t(d)=1-\sum_{j=1}^{t-1} b_j\frac{(d,d_j)}{d_j}.
\]
Choose $d_t\in\D_t$ maximizing $B_t(d)^2/d$, breaking ties by the smallest $d$. Record
\[
 b_t=B_t(d_t),\qquad w_t=b_t^2/d_t,\qquad S_t=S_{t-1}+w_t .
\]

\panel{\lead{Theorem 1.} For every enumeration of a nonempty $A$ with $1\notin A$, all $S_t<1$ and
\[
 \boxed{\displaystyle \dd(M_A)=\sum_{t\ge1}w_t.}\qquad
 \boxed{\displaystyle d(M_A)=1\ \Longleftrightarrow\
        \sum_{t\ge1}\frac{w_t}{1-S_{t-1}}=\infty.}
\]
The first formula holds even when natural density fails to exist. There are at most $t^2$ distinct candidates at step $t$.}

The quantity $w_t$ measures the decrease in mean squared error from a single correction. The divergence test adds the fraction of the remaining error removed at each step. It can be evaluated from the inputs and earlier choices alone.

\sub{Why an intersection can get a negative coefficient}
For $A=\{2,3\}$ in increasing order, the first two steps use $2$ and $3$. The multiples of $6$ have been counted with total coefficient $3/2$. The next update subtracts $1/2$ there. The limiting sum is $1/2+1/3-1/6=2/3$.
\begin{center}
\small
\begin{tabular*}{0.88\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
Step $t$ & 1 & 2 & 3 & 4 & 5\\\midrule
Selected $d_t$ & $2$ & $3$ & $6$ & $3$ & $6$\\
Coefficient $b_t$ & $1$ & $1/2$ & $-1/2$ & $1/4$ & $-1/4$\\
Partial sum $S_t$ & $1/2$ & $7/12$ & $5/8$ & $31/48$ & $21/32$\\\bottomrule
\end{tabular*}
\end{center}
\lead{Candidate count.} Each of at most $t$ available inputs is paired with at most $t$ integers from $\{1,d_1,\ldots,d_{t-1}\}$. The formulas use only rational arithmetic, order, gcd and lcm. The candidate count gives no runtime bound in terms of the desired accuracy.

\newpage
\heading{Proof of the series identity}
For a periodic real function write $\E$ for its average over any full period, equivalently the limit of the averages on $[1,N]$. Put $I_d(x)=\II_{\{d\mid x\}}$ and $q_F=1-d(M_F)$ for finite $F$. An event indicator is denoted by $\II_E$. All averages on this page can be taken over a common finite period for the terms in the calculation. Begin with $r_0=1$ and set
\[
 r_t=1-\sum_{j=1}^t b_j I_{d_j},\qquad z_t=\E r_t^2 .
\]
\lead{One step.} Fix $t$, abbreviate $r=r_{t-1}$ and put $\eta_t=\sqrt{w_t}$. Since $I_dI_e=I_{[d,e]}$ and $\E I_d=1/d$, the mean of $r$ on multiples of $d$ is
\[
 d\,\E[r I_d]=d\left(\frac1d-\sum_{1\le j<t}\frac{b_j}{[d,d_j]}\right)=B_t(d).
\]
Subtracting that conditional mean on these multiples minimizes $\E(r-b I_d)^2$ over $b$. The decrease is $B_t(d)^2/d$. Thus the maximizing rule gives
\[
 |\E[r I_d]|\le\frac{\eta_t}{\sqrt d}\quad(d\in\D_t),\qquad
 z_t=\E(r-b_t I_{d_t})^2=z_{t-1}-w_t. \tag{1}
\]
Every selected integer is a multiple of an input. Thus $r_t=1$ outside $M_{A_t}$, so $1-S_t=z_t\ge q_{A_t}>0$. The positivity follows by considering the residue $1$ modulo the common period. Thus $S_t\le d(M_{A_t})$ and, since $w_t\ge0$, $L=\lim_{t\to\infty} S_t$ exists.

\sub{The step that controls all overlaps}
Every earlier choice $d_j$ is tested again since some $a\in A_t$ divides $d_j$, giving $[a,d_j]=d_j$. Set $\delta_t=\sqrt t\,\eta_t$. By (1) and Cauchy--Schwarz,
\[
 \sum_{j<t,\ j\ge1}\frac{|b_j|}{\sqrt{d_j}}\le\sqrt{(t-1)S_{t-1}}\le\sqrt t,
 \qquad |z_{t-1}-\E r|=\Big|\sum_{1\le j<t} b_j\E[r I_{d_j}]\Big|\le\delta_t.
\]
For any $a\in A_t$, each $[a,d_j]$ with $0\le j<t$ is also tested. Multiplying the formula for $r$ by $r I_a$ gives
\[
 0\le\E[r^2 I_a]
 =\E[r I_a]-\sum_{1\le j<t} b_j\E[r I_{[a,d_j]}]
 \le\eta_t\left(\frac1{\sqrt a}+\sum_{1\le j<t}\frac{|b_j|}{\sqrt{[a,d_j]}}\right)
 \le 2\delta_t .\tag{2}
\]
Here $[a,d_j]\ge d_j$. The distinction between the first and second moments matters. Opposite signs can cancel in $\E[rI_a]$ even if $r$ is large on many multiples of $a$. Testing intersections with all earlier choices controls $\E[r^2 I_a]$ instead.

\sub{Passing to the limit}
Fix a finite $F\subseteq A$ of size $m$. Once $F\subseteq A_t$, for any $\varepsilon>0$ the following holds pointwise.
\[
 \II_{M_F}-\varepsilon\le (1-r)^2+\varepsilon^{-1}\sum_{a\in F}r^2 I_a.
\]
Off $M_F$ this is immediate. On $M_F$ use $2r\le\varepsilon+r^2/\varepsilon$ and the fact that at least one $I_a$ equals one. Take averages and use (2) and $\E(1-r)^2=S_{t-1}+2(z_{t-1}-\E r)$ to obtain
\[
 d(M_F)-\varepsilon-S_{t-1}\le(2+2m/\varepsilon)\delta_t.\tag{3}
\]
If $L<d(M_F)$, put $\varepsilon=(d(M_F)-L)/2$. Then $\delta_t$ stays bounded away from zero, so $w_t\ge c/t$ eventually for some $c>0$, contradicting $\sum w_t\le1$. Thus $L=\sup_{F\subseteq A,\ F\ {\rm finite}}d(M_F)$ by the upper bound above.

\newpage
\heading{From finite families to lower density}
We prove the finite approximation result of Davenport and Erd\H os [2] needed here. For a set $U\subseteq\N$ put
\[
 C_U(N)=|U\cap[1,N]|,\qquad H_U(N)=\sum_{n\le N,\ n\in U}\frac1n,
 \qquad H(N)=H_{\N}(N).
\]
\lead{Finite harmonic comparison.} For every finite family $F$ of positive integers and every $N\ge1$,
\[
 H_{M_F}(N)\le d(M_F)H(N).\tag{4}
\]
We argue by induction on $\sum_{a\in F} a$. The assertion is immediate for the empty family and for families containing $1$. Otherwise choose a prime $p$ dividing some member of $F$, and set
\[
 G=\{a\in F:p\nmid a\},\qquad J=G\cup\{a/p:a\in F,\ p\mid a\}.
\]
Both families have strictly smaller sum. Write $f,g,j$ for the indicators of $M_F,M_G,M_J$, respectively. When $p\nmid n$ we have $f(n)=g(n)$. At a multiple $pu$, we have $f(pu)=j(u)$ and $g(pu)=g(u)$. Consequently
\[
 C_{M_F}(N)=C_{M_G}(N)+C_{M_J}(\lfloor N/p\rfloor)-C_{M_G}(\lfloor N/p\rfloor).
\]
Dividing by $N$ and passing to the limit gives $d(M_F)=(1-1/p)d(M_G)+d(M_J)/p$. The weighted analogue has an additional factor $1/p$. Since $j-g\ge0$, extending its sum to $N$ gives
\[
 \begin{aligned}
 H_{M_F}(N)&=H_{M_G}(N)+\frac1p\sum_{u\le N/p}\frac{j(u)-g(u)}{u}\\
 &\le (1-1/p)H_{M_G}(N)+H_{M_J}(N)/p
 \le d(M_F)H(N).
 \end{aligned}
\]
This proves (4).

\sub{Arbitrary sets}
Let $D=\sup_{F\subseteq A,\ F\ {\rm finite}} d(M_F)$. Every finite subfamily gives a lower bound on $\dd(M_A)$, so $D\le\dd(M_A)$. For the opposite inequality take $F=A\cap[1,N]$ in (4). The multiples counted up to $N$ are exactly those of $F$, whence $H_{M_A}(N)\le D H(N)$.

If $\dd(M_A)>D$, there exists $c>D$ such that $C_{M_A}(n)\ge cn$ for all sufficiently large $n$. Summation by parts gives
\[
 H_{M_A}(N)=\frac{C_{M_A}(N)}{N}
    +\sum_{n=1}^{N-1}\frac{C_{M_A}(n)}{n(n+1)}
    \ge cH(N)-O(1).
\]
This contradicts $H(N)\to\infty$. Hence $D=\dd(M_A)$, which proves the series identity.

\sub{Divergence}
Set $u_t=w_t/(1-S_{t-1})$. If $L<1$ then $\sum u_t\le L/(1-L)$. Conversely, if $\sum u_t$ converges, choose $m$ with $\sum_{t>m}u_t\le1/2$. Then $L-S_m\le (1-S_m)/2$, so $L<1$. Since the counting ratios are at most one, lower density one is equivalent to natural density one. This proves Theorem 1.\hfill$\square$
\newpage
\heading{A test using membership in the set}
For $A\ne\varnothing$ with $1\notin A$, fix any $k\in A$. At step $i\ge1$, supply $i$ if $i\in A$ and supply $k$ otherwise. This gives a sequence with range $A$. Let $R_n(A,k)$ be the sum of $w_t/(1-S_{t-1})$ through step $n$ of this sequence, with $R_0=0$.

\panel{\lead{Corollary.} For every $A\subseteq\N$, the set $M_A$ has density one if and only if
\[
 1\in A \quad\text{or}\quad
 \bigl(\exists k\in A\bigr)\bigl(\forall M\in\N\bigr)\bigl(\exists n\in\N\bigr)\ R_n(A,k)\ge M .
\]
When $1\in A$, the first alternative suffices and no quotients need be evaluated.}

For completeness, set $R_n(A,k)=0$ if $1\in A$. For the empty set both alternatives fail. If $1\in A$, every positive integer is covered. In the remaining case the partial sums are nondecreasing, so the threshold test is equivalent to divergence by Theorem 1. With $k$ given, each individual comparison uses finitely many membership queries and exact rational calculations. This does not supply a finite decision procedure for all sets.

\sub{A quantitative consequence}
Suppose $F\subseteq A_s$, $m=|F|$ and $N\ge s\ge1$. Put $H=\sum_{t=s}^N 1/t$. Since $\sum_{t=s}^N\delta_t^2/t\le1$, some $t$ in this interval satisfies $\delta_t\le H^{-1/2}$. Applying (3) at this $t$ with $\varepsilon=\sqrt{2m/\sqrt H}$ when $m>0$ and using monotonicity gives
\[
 d(M_F)-2H^{-1/2}-2\sqrt{2m}\,H^{-1/4}\le S_N\le\dd(M_A).
\]
The case $m=0$ is immediate. This estimates recovery of the contribution of an already known family. Further inputs can still change the final density.

\sub{Checking the formal proof}
The file \texttt{Erdos691.lean} imports only mathlib modules. All names below are in the namespace \texttt{E691}. Lean index $t$ represents paper step $t+1$. In both conventions $S_t$ counts $t$ completed steps.
\begin{center}
\small
\begin{tabular*}{0.98\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Claim & Lean declaration\\
\midrule
Exact rational algorithm and tie rule & \texttt{greedy\_run}\\
Harmonic bound and lower density & \texttt{finite\_mean}, \texttt{lower\_le}, \texttt{dens\_le\_lower}\\
Energy and local moments & \texttt{Run.energy}, \texttt{Run.local\_bound}\\
Theorem 1 & \texttt{theorem\_one}, \texttt{rational\_criterion}\\
All positive sets and the corollary & \texttt{erdos691}, \texttt{arithmetic\_criterion}\\
Finite interval bound & \texttt{Run.recovery}\\
\bottomrule
\end{tabular*}
\end{center}
\sub{References}
{\small
\source{1}{P. Erd\H os, \href{https://numdam.org/item/AST_1979__61__73_0.pdf}{Some unconventional problems in number theory}, Ast\'erisque 61 (1979), 73--82, p.~77.}
\source{2}{H. Davenport and P. Erd\H os, \href{https://www.renyi.hu/~p_erdos/1936-04.pdf}{On sequences of positive integers}, Acta Arith. 2 (1936), 147--151, \S1 and Theorem 1(b).}
\source{3}{W. Howe, G. Huffman, J. Kohlmeyer and L. Kruer, \href{https://hexagonmath.org/2611.00747v1}{A divisor-closed criterion for Behrend sequences}, Hexagon 2611.00747v1 (2026), Theorem 1.1.}
\source{4}{S. Mallat and Z. Zhang, \href{https://www.di.ens.fr/~mallat/papiers/MallatPursuit93.pdf}{Matching pursuits with time-frequency dictionaries}, IEEE Trans. Signal Process. 41 (1993), 3397--3415, especially Lemmas 1--2.}
}
\end{document}